\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Sharp remainders for odd polygon paths]{Sharp remainder orders for minimum convex hulls of paths of regular odd polygons}
\begin{abstract}
For each sufficiently large fixed odd $k$, let $A_k$
be the limiting minimum hull area per cell for regular
$k$-gons joined along whole sides. We prove that requiring
a path with disjoint nonconsecutive cells makes the
remainder above $nA_k$ of exact order $n^{d/(2d-1)}$,
where $d=\varphi(k)/2$. More generally an improvement
in order requires linearly many additional contacts.
In one residue class a flat facet permits lateral motion
without any increase in the local area. We use only one
scalar projection of each displacement error. A convex
combination of such projections excludes cancellation of
progress on short parts of a dual tree.
\end{abstract}
\maketitle

\section{The result}
Following \cite[II.10 and II.11(6)]{K}, take $n$ congruent
regular $k$-gons of apothem $1/2$ with disjoint interiors
and connected graph of whole-side contacts. Write $H_k(n)$
for the least convex hull area and $H_k^p(n)$ for the
least area if the cells must form a path of such contacts
with nonconsecutive cells disjoint even on their boundaries.
Set
\[
 t=\pi/k,\, D=\sqrt3/2,\, d=\varphi(k)/2,\,
 g=(1+\sec t)/2,\, H=\frac{1-\cos t}{\cos(\pi/3-t)}.
\]
Here $\varphi$ denotes Euler's function. For $k=6l+1$
write $c_1=\cos(t/2)$, $s_1=\sin(t/2)$ and let $(X,Y)$
be the solution of
\[
  u_{2\pi/3-t/6}\cdot(X-c_1,Y)=g,\,
  u_{\pi/3-5t/6}\cdot(X,Y-s_1)=1,\,
  u_a=(\cos a,\sin a).
\]
For odd $k$ put
\[
 A_k=\begin{cases}
   c_1Y & k\equiv1\pmod6,\\
   D(1+H)& k\equiv3\pmod6,\\
   g\cos(\pi/6-t/3)& k\equiv5\pmod6 .
 \end{cases}
\]
\begin{theorem}\label{main}
For every sufficiently large fixed odd $k$ as $n\to\infty$,
\[
 H_k^p(n)-nA_k=\Theta_k(n^{d/(2d-1)}),\qquad
 H_k(n)-nA_k=\Theta_k(\sqrt n).
\]
In any configuration of hull area $V$ let $s$ be the
number of touching pairs outside a fixed whole-side
spanning tree. Then with $T=1+\max(0,V-nA_k)$,
\[
                         n=O_k(T^{2-1/d}+s).
\]
\end{theorem}
The ordinary result is from \cite{T,A,F} and the strict
upper bound from \cite{F}. Thus only the last assertion
needs proof. It implies the strict lower bound by taking
$s=0$. As in those papers the threshold in $k$ is not
numerical.
We first prove a scalar form of the dual estimate
in \cite{Dual,Even}. Constants can depend on $k$.

\section{A scalar estimate for a plane graph}
Fix coordinates with one normal horizontal. Use the
field $L=\mathbb Q(\cos(2t))$ of degree $d$, and call
a vector algebraic here if its coordinates $(x,y/\sin(2t))$
belong to $L^2$. Define
\[
                [a,b]=\det(a,b)/\sin(2t).
\]
This alternating form takes algebraic vectors to $L$.
All possible tree steps are algebraic, since the two
normal grids together consist of multiples of $t$,
and $k$ is odd, so $e^{\mathrm i t}$ is a signed power
of $e^{2\mathrm i t}$.

\begin{lemma}\label{plane}
Consider a connected plane straight line graph on the
centres containing the spanning tree. Suppose it has
at least $c n-O(T)$ selected triangles or quadrilaterals
for a fixed $c>0$, with two non-tree
edges each. Every non-tree edge belongs to at least one
selected face. The other faces, including the outside,
have $O(T)$ boundary occurrences altogether. Edge lengths
are bounded and the diameter of the sites is $O(T)$.

Assign each oriented edge vector $w$ an ideal vector
$w^0$ from a fixed finite algebraic set, reversing with
the orientation. Require exactness on tree edges and
closure of the ideal boundary on each selected face.
For a passage through a selected face from one non-tree
edge to the other, orient each crossed edge so the passage
goes from its left face to its right face. The error
$e=w-w^0$ is the same on both by closure. Let $a$ be the
displacement of their midpoints in order of passage.
Assume the vectors $a$ belong to a fixed finite set of
nonzero algebraic vectors, and
\[
            \rho=[a,e]\ge0,\qquad \sum\rho=O(T),
\]
summing over selected faces. At most $O(s)$ of these
faces have $\rho=0$. Then $n=O(T^{2-1/d}+s)$.
\end{lemma}
\begin{proof}
Reversing the passage negates both $a$ and $e$, leaving
$\rho$ unchanged. Choose $0<h\le1$ and set
$R=h^{-1/(d-1)}$. Delete the two non-tree edges of
each selected face with $\rho=0$ or $\rho>h$.
There are $O(s+T/h)$ deletions. The non-tree edges
in the plane dual form a tree, since deleting them
leaves one face and Euler's formula gives their count.
Our deletions contract edges of this dual tree.

With the face on the left, sum the errors around each
current face $F$, counting both traversals of bridges.
The result $q(F)$ is the sum of the original face sums
merged into $F$ by cancellation. Selected faces contribute
zero. Thus $q(F)$ is a sum of $m(F)$ signed ideal vectors,
where $m(F)$ counts the original unselected boundary
occurrences merged into $F$ and
$\sum_F m(F)=O(T)$. Indeed the actual boundary vectors
sum to zero on each original face.

We repeatedly use the following observation. A positive
number at most $h$ which is a sum of $m$ elements of
a fixed finite subset of $L$ requires $m\gg R$.
Clear a common denominator to algebraic integers and
take the absolute field norm. The distinguished factor
is $O(h)$ and each other factor is $O(m)$. The product
is at least one.

For a dual leaf the sole surviving non-tree edge has
error $\pm q(F)$. It originally belonged to a selected
face with $0<\rho\le h$, even if that face later merged.
Thus $m(F)\gg R$ by the observation applied to the
functional $\pm[a,\cdot]$. There are $O(T/R)$ leaves,
so also $O(T/R)$ vertices of degree at least three.
There are $O(1+T/R)$ chains between such ends after
suppressing degree-two vertices, allowing a trivial tree.

Orient one chain. At an internal face the difference
of outgoing and incoming errors equals $q(F)$ with our
orientation convention. For each surviving selected face
along the chain record the accumulated sum of $m$ on
earlier internal faces. Group these selected faces by
the integer part of this sum divided by $\epsilon R$,
where $\epsilon>0$ is fixed below. The number of groups
over all chains is $O(1+T/R)$. Within one group every
error differs from the first by a sum of fewer than
$\epsilon R$ signed ideal vectors, since surviving
selected faces have $m=0$.

We claim that the midpoint displacements of a group
lie in an open half-plane through the origin. Otherwise
their convex hull contains zero. Choose a minimal subset
with positive coefficients $\lambda_i$ summing to one
and $\sum_i\lambda_i a_i=0$. The vectors are affinely
independent by minimality, so there are at most three
and the coefficients belong to $L$ by solving in scaled
coordinates. There are only finitely many choices.
Writing $e_*$ for the first error gives
\[
       0<\sum_i\lambda_i\rho_i
          =\sum_i\lambda_i[a_i,e_i-e_*]\le h .
\]
This is a sum of at most $3\epsilon R$ terms from a
fixed finite subset of $L$. The norm observation excludes
it for a sufficiently small uniform $\epsilon$.

Finiteness now supplies a positive lower bound for the
projection of every displacement in a group on a common
unit direction chosen for that group. From the first
incoming midpoint to the last outgoing midpoint the
total projection is $O(T)$. Intermediate unselected or
merged faces cost at most their boundary lengths, and
no such internal face is used by two groups. Their total
length is $O(T+s+T/h)$ by the original exceptional
bound and the bounded perimeters of selected faces
touched by deletions. Each surviving selected face is a
degree-two vertex. Counting also the lost faces gives
\[
               n=O(T+T^2/R+s+T/h).
\]
Take $h=T^{-(d-1)/d}$ to finish.
\end{proof}

\section{Geometric inputs}
We explain how to read the necessary stability information
from the proofs of \cite{T,A,F}, using the same spanning tree.
All three give $\operatorname{per}(P)=O(T)$ for the hull
$P$ of the centres, including the doubled segment convention.
We take $k$ large enough for all their local estimates.
The two cell orientations are called types. They differ by
a half-turn, and tree edges always join opposite types.

In each application start with $2n-O(T)$ distinct
near-equilateral triangles on the sites with sides shorter
than $\sqrt2$. These edges and the tree are plane. Indeed
the closed disk on any such edge as diameter contains
no other site by the squared distance identity and unit
separation. A proper crossing would give a quadrilateral
with each angle less than a right angle. No edge can
pass through a third site, and no triangle contains another
site since the diameter disks cover the triangle. Thus
these triangles are faces. By the planar edge bound all
other face walks together have $O(T)$ occurrences.
When the triangles come in pairs we erase the shared
diagonal of each pair. This merges just the two triangles
and leaves the exceptional walks unchanged. In all cases
we keep only the tree and sides of the indicated faces.

First consider a pair with local coordinates
\[
 Z=(0,0),\quad B=(-c,-b),\quad C=(c,-b),\quad
 Q=(x,-y)
\]
where $ZB,ZC$ are tree edges and the diagonal $ZQ$
joins like types. The two non-tree sides are $BQ,CQ$.
Replace $Q$ by $Q^0=(0,-Y_0)$ to define ideal vectors.
For passage from $BQ$ to $CQ$ the crossed vectors
point from $Q$ to $B,C$, so
\[
      a=(c,0),\qquad e=(-x,y-Y_0),\qquad
      \rho=c(y-Y_0)/\sin(2t).
\]
These formulas use positively oriented coordinates.
In global coordinates $a=(C-B)/2$ is algebraic, and
$Q^0-Z$ is algebraic whenever the vertical is a normal
up to sign and $Y_0\in L$. We verify agreement across
shared edges separately.

\section{Odd multiples of three}
Use the good centres, like pairs $W$ and surpluses $E_e$
of \cite[Sections 2--4]{T}. In that notation the number
of bad centres and the sum $E$ of like surpluses are
both $O_k(T)$. Indeed in the projection lemma the
coefficient of $E$ is $1-O(t)$, and in the area lemma
the loss $O(t^4)J$ is $O(t)E$ by the displayed slack
bound there. Retaining half the positive contribution
for small $t$ leaves the same positive bad-centre term.
In particular $|W|\ge n-O(T)$.

Each member of $W$ is the intervening pair $ZQ$ of
a wedge with the above coordinates, with
\[
         c=D,\qquad b=1/2,\qquad Y_0=1+H.
\]
Both triangles have a unique like side, so distinct
wedges give disjoint pairs of triangles. All sites
are in the stated near-equilateral positions since
the wedge centre is good. The vertical is a normal
up to sign and $H\in L$ since $\pi/3$ is a multiple
of $t$. The wedge proof in \cite{T} yields
\[
      y-Y_0=E_{ZQ}\ge0,\qquad |x|\le 2 E_{ZQ}.
\]
Indeed putting $u=y-1$, the smaller horizontal distance
to $B,C$ requires
$\cos t+u\cos(\pi/3\pm t)-|x|\sin(\pi/3\pm t)\ge1$
for one choice of sign. Use the larger cosine and
$\sin(\pi/3\pm t)>1/2$ for small $t$.
At equality $Q=Q^0$, and $BQ,CQ$ both give extra
contacts by the facet test in \cite[Section 5]{T}.
Each such side is used at most twice.

Discard wedges with $E_{ZQ}$ above a sufficiently small
positive constant depending on $k$ before forming the
graph. Only $O_k(T)$ are lost. The finite set of distinct
ideal oriented vectors has positive minimum separation.
Taking the cutoff so that each deviation is below one
third of this separation gives consistent ideal vectors
even between differently oriented wedges. The required
sum of $\rho$ is bounded by the sum of surpluses. This
proves the theorem in this class by Lemma~\ref{plane}.

\section{The class $6l+5$}
Take the removed pairs in \cite[Sections 4--5]{F}.
Their number is $n-O_k(T)$ and the sum of their excess
areas over $A_k$ is $O_k(T)$. To see both estimates
explicitly, retain the excess of each removed pair in
the area sum. In the notation there the residual positive
terms are constant multiples of $tb$ and $\eta tq$,
absorbing the loss $O(t^2)(1+b+q)$ for sufficiently
small $t$. Hence $b+q=O_k(T)$ and the pair count follows.
Short sectors have a strict margin at least $Dt^2/24$
by the short-sector lemma there. This uniform version
follows by the same local limit argument, as the limiting
lower coefficient of the margin is $D/12$. Thus dropping
all short pairs costs only $O_k(T)$.

The remaining pairs are precisely the two-triangle
sectors of that paper. They have
\[
 \alpha=\pi/6-t/3,\quad c=\cos\alpha,\quad
 b=\sin\alpha,\qquad Y_0=g .
\]
The downward bisector is a normal at $Z$ and $g\in L$.
The ray $ZQ$ makes angle at most $t/3+o(t)$ with it in
the tight local limit. We may require the angle to be
at most $0.35t$ by choosing the fixed neighbourhood and
slack tolerance in \cite[Section 5]{F} accordingly.
Indeed failure for growing radii and decreasing tolerances
as $k$ tends to infinity contradicts the two-triangle
lemma there. The same choice gives $y=1+o(t)$ in the
limit because the internal weight is zero. Thus we may
require $|x|\le0.36t$ and $|y-g|\le0.01t$.
Since the direction is within $t/2$ of the bisector,
the like-type facet requires $y\ge g$, with an extra
contact on $ZQ$ when equality holds. The excess area
is exactly $c(y-g)$, so $\sum\rho=O_k(T)$.
Unlike the previous class, the lateral error need not
be controlled by this excess.

It remains to verify consistency. Viewed from $B$ or $C$
towards the ideal $Q^0$, the angle from the tree step
towards $Z$ is, up to sign,
\[
 \psi=\alpha+\arctan((g-b)/c)=\pi/3-t/6+O(t^2).
\]
Indeed at zero the derivative of the arctangent is
$D^2/3-1/12=1/6$. Thus relative to the normal grid of
the starting type the two alternatives are
$\pm(2l+3/2)t+O(t^2)$ modulo $2t$.
Reversal gives the same alternatives relative to the
other type since its grid is opposite. All ideal vectors
have the same length tending to one, so distinct ones
for a fixed starting type are separated by at least
$0.9t$ for small $t$. Actual deviations are below $0.38t$.
This proves consistency even when the shared edge is
read in reverse. Lemma~\ref{plane} applies.

\section{The class $6l+1$}
Use the regular neighbourhoods of \cite[Sections 4--6]{A}.
The area sum in that proof retains positive multiples
of $tb$ and $\eta tq$ after absorbing quadratic errors,
so all but $O_k(T)$ centres have the parallel-row
description, including a fixed number of neighbours.
The local conclusion with any fixed extra radius follows
by enlarging the inspection radius. In a gap take one
row with sites $(2ic_1,0),((2i+1)c_1,s_1)$, the next
translated by $(x-c_1,y)$, reflecting as needed.
Write $v=y-Y$ and $u=x-X$. The facet inequalities give
$v\ge0$ and $|u|\le5v/2$. Moreover the sum of $v$
over these local gap incidences is $O_k(T)$. In fact
each of the two fan functions in \cite[Section 5]{A}
gains at least
\[
                 v/5-|u|/40\ge 11v/80
\]
over its reference value, by the derivative bounds there.
The reference values sum to $A_k$ and these gains may
be retained in the area sum since the transfer is zero
and degree is two at the regular centres.

Use the six consecutive-neighbour triangles around each
such centre. They are the usual triangles between adjacent
zigzag rows, each with exactly one tree base. Indeed the
six neighbours in the displayed array are the two row
neighbours and two from each adjacent row, and their
cyclic order persists from the limiting triangular grid.
By counting incidences there are at least $2n-O_k(T)$
distinct triangles. For a triangle in tthe stated gap replace
$(x,y)$ by $(X,Y)$ to define the two ideal cross vectors.
Dropping local incidences with $v$ above any fixed positive
cutoff costs $O_k(T)$ triangles. The finite separation
argument as for odd multiples of three therefore gives
consistent assignments once algebraicity is checked.

For that check the global ideal translation is the
unknown vector $r$ with local components $(X-c_1,Y)$.
The equations of the first section prescribe scalar
products of $r$ and $r+(c_1,-s_1)$ with two independent
facet normals, with right sides $g$ and one respectively.
The added vector is a row step and the normals belong to
the two grids by \cite[Section 2]{A}. In scaled global
coordinates these are linear equations over $L$ since
$\sin^2(2t)\in L$. Thus $r$ and every ideal cross vector
are algebraic, also for reflected patches.

For passage between the two cross sides the midpoint
step is half a tree step. Taking the passage to the right,
the error in row coordinates is $(u,v)$ for crossings
oriented upwards, whether the tree base is below or above.
Thus
\[
     \rho=(c_1v\pm s_1u)/(2\sin(2t)).
\]
The same bounds hold under reflection by orienting
crossings again from left face to right face.
This is comparable to $v$ with positive constants
depending on $k$. If it vanishes the ideal gap occurs,
so the like-type displacement $(X-c_1,Y)$ gives an
extra contact in the local patch. Each such contact
accounts for boundedly many triangles by unit separation
and the fixed patch size. This verifies the remaining
hypotheses of Lemma~\ref{plane} and completes the proof.

The file \texttt{Item21OddDual.lean} checks the weighted
cancellation and small-charge contradiction conditional
on the norm bound, grouping estimates and local algebra.
The graph construction, number field and geometric
arguments are written proofs.

\end{document}